\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dis}{\operatorname{dis}}

\newcommand{\SC}{\widetilde{S}^C_n}
\newcommand{\SD}{\widetilde{S}^D_n}
\newcommand{\cost}{\$}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cut}[1]{\Phi_{#1}}
\newcommand{\tr}[2]{\langle(#1\ \,#2)\rangle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{A formula for the cost of elements in affine type D}
\hypersetup{pdftitle={A formula for the cost of elements in affine type D},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 4, 26 December 2026}
\maketitle
\begin{abstract}
Lewis and Tenner defined a cost for the elements of the classical finite and affine Weyl groups, where these groups act on the integers. The cost of a reflection is half of its total displacement, and the cost of an arbitrary element is the smallest total cost of a factorization into reflections. They asked for a formula for the cost in affine type D. We give such a formula. It is a sum over the places between consecutive integers, up to symmetry, and each summand depends only on how often this place is crossed by the paths from the integers to their images. As a corollary we obtain their conjecture that the cost of an element is at least half of its total displacement and at most its total displacement, with a description of the elements that attain the upper bound. The formula and the conjecture are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $n\ge2$, $M=n+1$, and $N=2M=2n+2$. An \emph{affine signed permutation} is a bijection $w:\Z\to\Z$ with $w(-i)=-w(i)$ and $w(i+N)=w(i)+N$ for all $i$. These bijections form the group $\SC$, a Coxeter group of affine type~C \cite{ee}. It follows that $w(N-i)=N-w(i)$ and that $w$ fixes all multiples of $M$. An element is determined by its \emph{window} $[w(1),\dots,w(n)]$. The group of affine type~D is
\[
\SD=\{w\in\SC:\ \#\{i>0:w(i)<0\}\text{ and }\#\{i>M:w(i)<M\}\text{ are even}\}.
\]
The \emph{total displacement} of $w$ is $\dis(w)=\sum_{i=1}^n|w(i)-i|$.

Two integers are in the same \emph{class} if they are congruent modulo $N$ up to sign. Let $x\ne y$, and suppose that some element of the group exchanges $x$ and $y$. The \emph{transposition} $\tr xy$ is the element that exchanges $x$ and $y$ and fixes all integers outside the classes of $x$ and $y$. The transpositions are the reflections of the Coxeter group. In $\SD$ they are the elements $\tr xy$ where $x$ and $y$ are in different classes and are not multiples of $M$ (see Section~\ref{sec:par}), and $\dis(\tr xy)=2|x-y|$.

Lewis and Tenner~\cite{lt} defined the cost of a transposition as $\cost(t)=\dis(t)/2$ and the cost of an element $w$ as
\[
\cost(w)=\min\{\cost(t_1)+\dots+\cost(t_k):\ w=t_1\cdots t_k\text{ with transpositions }t_1,\dots,t_k\}.
\]
They found formulas for $\cost(w)$ in the finite types A, B, and D and in the affine types A and C, and they conjectured a formula in affine type~B, which is proved in~\cite{b}. For affine type~D they stated a conjecture (Theorem~\ref{thm:conj} below) and asked whether there is a formula for $\cost(w)$ \cite[Question~4.4]{lt}. We give such a formula.

For $0\le j\le n$ the \emph{cut} $j$ is the place $j+\frac12$ on the real line. Its \emph{images} are the places $\pm(j+\frac12)+kN$ with $k\in\Z$. Every place $c\in\Z+\frac12$ is an image of exactly one of the cuts $0,\dots,n$. For $w\in\SC$ and $i\in\Z$ let
\begin{align*}
d_j(i)&=\text{the number of images of the cut $j$ between $i$ and $w(i)$},\\
f_j&=\sum_{i=1}^nd_j(i),\qquad m_j=\max_{1\le i\le n}d_j(i).
\end{align*}
We will see that $f_j$ is even. We say that $w$ \emph{keeps a side} of the cut $j$ if $w$ maps the set $[-j,j]\cap\Z$ to itself or the set $[j+1,N-j-1]\cap\Z$ to itself. Let $b_j=1$ if $w$ keeps a side of the cut $j$ and $f_j/2$ is odd, and let $b_j=0$ otherwise.

\begin{theorem}\label{thm:main}
Let $n\ge2$. For all $w\in\SD$,
\[
\cost(w)=\sum_{j=0}^n\max\Bigl(\frac{f_j}2+b_j,\ m_j\Bigr).
\]
\end{theorem}

For example, let $n=2$ and let $w$ have the window $[-10,1]$. Then $(f_0,f_1,f_2)=(4,4,4)$ and $(m_0,m_1,m_2)=(4,3,4)$, and all $b_j$ are $0$. So $\cost(w)=11$, and $w=\tr14\,\tr1{{-2}}\,\tr1{{-4}}$ is an optimal factorization. For $n=4$ let $w$ have the window $[-1,-2,4,3]$. Then $(f_0,\dots,f_4)=(4,2,0,2,0)$, $(m_0,\dots,m_4)=(2,2,0,1,0)$, and only $b_1=1$, because $w$ keeps $\{-1,0,1\}$. So $\cost(w)=2+2+0+1+0=5$.

Since $\sum_{j=0}^nd_j(i)=|w(i)-i|$, we have $\sum_{j=0}^nf_j=\dis(w)$. So if all $m_j$ are at most $f_j/2$ and all $b_j$ are $0$, then the cost is $\frac12\dis(w)$, as for permutations in finite type~A. The summands with $m_j>f_j/2$ and with $b_j=1$ measure the difference. The formula implies Conjecture~4.3 of~\cite{lt}. Here $[n]=\{1,\dots,n\}$.

\begin{theorem}\label{thm:conj}
Let $n\ge2$. For all $w\in\SD$ we have $\tfrac12\dis(w)\le\cost(w)\le\dis(w)$. Moreover, $\cost(w)=\dis(w)$ if and only if the window of $w$ is
\begin{equation}\label{eq:sp}
[1,\dots,i-1,\ i+2kN,\ i+1,\dots,n]\qquad\text{for some }i\in[n]\text{ and }k\in\Z .
\end{equation}
\end{theorem}

The second version of this note proved only Theorem~\ref{thm:conj}, by a different induction. That proof is still a part of the formalization.

\section{Preliminaries}
\subsection{The evenness conditions}\label{sec:par}
\begin{lemma}\label{lem:par}
For $w\in\SC$ we have
\[
\#\{i>0:w(i)<0\}=\sum_{i=1}^n\left|\fl{\frac{w(i)}N}\right|,\qquad
\#\{i>M:w(i)<M\}=\sum_{i=1}^n\left|\fl{\frac{M-w(i)}N}\right|.
\]
\end{lemma}
\begin{proof}
Let $i\in[n]$ and $w(i)=mN+\rho$ with $0<\rho<N$. The positive integers in the class of $i$ are $i+jN$ with $j\ge0$ and $-i+jN$ with $j\ge1$. Their images are $\rho+(m+j)N$ and $-\rho+(j-m)N$. The first one is negative if and only if $j<-m$, and the second one if and only if $j\le m$. So there are $|m|$ negative images. This proves the first formula. We get the second formula when we apply the first one to the map $i\mapsto M-w(M-i)$, because $w(j)>M$ for $j<M$ if and only if $w(N-j)<M$ for $N-j>M$.
\end{proof}

We can now verify the description of the transpositions. Let $t\in\SC$ exchange $x$ and $y$ and fix all integers outside their classes. If $x$ and $y$ are in the same class, then $t$ has exactly one nonfixed place $a$ in $[n]$, and $t(a)=-a+kN$ for some $k$. The sums in Lemma~\ref{lem:par} are $|k-1|$ and $|k|$, and they are not both even. So $t\notin\SD$. If $x$ and $y$ are in different classes, then $t$ has two nonfixed places $a,b$ in $[n]$, and either $t(a)=b+kN$, $t(b)=a-kN$, or $t(a)=-b+kN$, $t(b)=-a+kN$. The sums are $2|k|,2|k|$ in the first case and $2|k-1|,2|k|$ in the second case. So $t\in\SD$.

\subsection{Regions and paths}
Fix a cut $j$. Its images divide the real line into \emph{regions}. We number them from left to right by integers such that the region of $0$ has the number $0$, and we write $\rho_j(z)$ for the number of the region of $z\in\Z$. Then
\begin{equation}\label{eq:rho}
\rho_j(-z)=-\rho_j(z),\qquad\rho_j(z+N)=\rho_j(z)+2,\qquad d_j(i)=|\rho_j(w(i))-\rho_j(i)| .
\end{equation}
The regions with even numbers are the translates of $[-j,j]$, and the regions with odd numbers are the translates of $[j+1,N-j-1]$. So the parity of $\rho_j(z)$ depends only on the class of $z$, and we call it the \emph{type} of the class. A region of one type is preserved by $w$ if and only if all of them are. Since every $c\in\Z+\frac12$ is an image of exactly one cut,
\begin{equation}\label{eq:sum}
\sum_{j=0}^n\bigl(\rho_j(y)-\rho_j(x)\bigr)=y-x\qquad(x,y\in\Z).
\end{equation}

The \emph{path} of $z$ is the interval between $z$ and $w(z)$. It goes up if $w(z)>z$ and down if $w(z)<z$. The paths of a class are the images of one path under the maps $z\mapsto\pm z+kN$. So $d_j(i)$ depends only on the class of $i$, and if $w(i)\ne i$, then the class of $i$ has paths that go up and paths that go down. If $r$ is a class and $\ell$ is an integer of the type of $r$, then by~\eqref{eq:rho} the class $r$ has a path from the region $\ell$ up to the region $\ell+d_j(r)$ and a path from the region $\ell$ down to the region $\ell-d_j(r)$ (for $d_j(r)=0$ these paths stay in the region). We use this many times.

\begin{lemma}\label{lem:flux}
Let $w\in\SC$ and let $c$ be an image of the cut $j$. For a class $r$ let $u(r)$ and $v(r)$ be the numbers of its paths that cross $c$ upwards and downwards. Then $u(r)+v(r)=d_j(r)$, and $\sum_ru(r)=\sum_rv(r)=f_j/2$. In particular, $f_j$ is even.
\end{lemma}
\begin{proof}
The maps $z\mapsto\pm z+kN$ give a bijection between the images of the cut $j$ on one path of $r$ and the paths of $r$ that cross $c$ in one of the two directions. This proves the first claim. Let $s(z)=\fl{(z-c)/N}$. The class of $i$ consists of the integers $i+kN$ and $-i+kN$, so
\[
u(r)-v(r)=s(w(i))-s(i)+s(-w(i))-s(-i)=\tau(w(i))-\tau(i),\qquad \tau(z)=s(z)+s(-z)
\]
for each $i$ in $r$. The function $\tau$ is constant on classes, and $w$ permutes the classes. So the sum of $u(r)-v(r)$ over all classes is $0$.
\end{proof}

\begin{lemma}\label{lem:keep}
If $w\in\SC$ keeps a side of the cut $j$, then all $d_j(i)$ are even. More precisely, the classes of the type of this side do not cross the cut, and all other paths cross these regions completely or not at all.
\end{lemma}
\begin{proof}
The map $w$ is injective and maps the finite set of integers in a region of this type to itself. So it is a bijection of this set, and no path enters or leaves the region.
\end{proof}

We write $\cut j(w)=\max(f_j/2+b_j,m_j)$. By Lemma~\ref{lem:keep}, $m_j$ is even if $w$ keeps a side of the cut $j$. So we have the following description, which we use from now on.

\begin{lemma}\label{lem:least}
$\cut j(w)$ is the smallest integer $k$ such that $k\ge f_j/2$, $k\ge d_j(i)$ for all $i$, and $k$ is even if $w$ keeps a side of the cut $j$. If $w$ keeps a side of the cut $j$, then an odd $k$ with $k>f_j/2$ and $k\ge d_j(i)$ for all $i$ also satisfies $k\ge\cut j(w)$.\qed
\end{lemma}

For the second statement, note that $k-1$ is even and is at least $f_j/2$ and at least all $d_j(i)$, because these are even.

Now let $w'=w\,\tr xy$, where $x<y$ are in different classes and are not multiples of $M$. We write $d_j',f_j'$ for the numbers of $w'$. Then $w'(x)=w(y)$ and $w'(y)=w(x)$, and $w'(z)=w(z)$ for all $z$ outside the classes of $x$ and $y$. Let
\[
e_j=\rho_j(y)-\rho_j(x)
\]
be the number of images of the cut $j$ between $x$ and $y$.

\section{The lower bound}\label{sec:low}
\begin{lemma}\label{lem:low}
We have $\cut j(w)\le\cut j(w')+e_j$ for all $j$.
\end{lemma}
\begin{proof}
We omit the index $j$. Let $k=\Phi(w')+e$. By the triangle inequality, $d(x)\le e+d'(y)$ and $d(y)\le e+d'(x)$. So $f\le f'+2e\le2k$ and $d(i)\le k$ for all $i$. By Lemma~\ref{lem:least} it remains to show that $k$ is even if $w$ keeps a side of the cut and $f=2k$. In this case $f=f'+2e$, and therefore
\begin{equation}\label{eq:eq}
d(x)+d(y)=d'(x)+d'(y)+2e .
\end{equation}
Let $R$ be the type of the regions that $w$ keeps.

If neither $x$ nor $y$ is of type $R$, then $w'$ agrees with $w$ on the regions of type $R$ and keeps them. So $\Phi(w')$ is even. Since $x$ and $y$ have the same type, $e$ is even, too.

If both $x$ and $y$ are of type $R$, then $d(x)=d(y)=0$, and by~\eqref{eq:eq} $e=0$ and $d'(x)=d'(y)=0$. So $w'$ keeps the regions of type $R$, and $k=\Phi(w')$ is even.

If exactly one of them is of type $R$, then $e$ is odd. By symmetry, let $x$ be of type $R$. Then $d(x)=0$ and $d(y)\le e+d'(x)$, and~\eqref{eq:eq} gives $d'(y)+e\le0$, a contradiction.
\end{proof}

By~\eqref{eq:sum}, $\sum_je_j=y-x=\cost(\tr xy)$. All summands of the formula are $0$ for $w=1$. By induction on the number of factors, $\sum_j\cut j(w)\le\cost(w)$ for all $w\in\SD$.

For the other inequality it is enough to show the following.

\begin{proposition}\label{prop:step}
Let $w\in\SD$ and $w\ne1$. There are $x<y$ in different classes that are not multiples of $M$ such that $w'=w\,\tr xy$ satisfies $\cut j(w')+e_j\le\cut j(w)$ for all $j$.
\end{proposition}

Then $\sum_j\cut j(w')+\cost(\tr xy)\le\sum_j\cut j(w)$, and $\cost(w)\le\sum_j\cut j(w)$ follows by induction on $\sum_j\cut j(w)$. For $e_j=0$ the inequality in Proposition~\ref{prop:step} follows from Lemma~\ref{lem:low} with $w$ and $w'$ exchanged, so we only need to consider cuts with $e_j>0$.

\section{Good pairs}
We call $x<y$ a \emph{descent pair} if $x$ and $y$ are in different classes and
\[
A\le x<y\le D\qquad\text{with }A=w(y),\ D=w(x).
\]
Then $x$ and $y$ are not fixed, so they are not multiples of $M$. For a cut $j$ let
\[
a_j=\rho_j(x)-\rho_j(A),\qquad g_j=\rho_j(D)-\rho_j(y).
\]
We have $d_j(x)=e_j+g_j$, $d_j(y)=a_j+e_j$, $d'_j(x)=a_j$, $d'_j(y)=g_j$, and hence $f'_j=f_j-2e_j$. A \emph{third} class is a class that does not contain $x$ or $y$. We call the descent pair \emph{good} if the following conditions hold for every third class $r$.
\begin{enumerate}
\item[(G1)] If $s\in r$ and $s<y$, then $w(s)\le D$.
\item[(G2)] There are no $s,t\in r$ such that $s<A$ and $w(s)>x$, and $t>x$ and $w(t)<A$.
\item[(G3)] If $e_j>0$ and $d_j(r)\ge a_j+g_j+2$, then $d_j(r)=2$.
\end{enumerate}

\begin{lemma}\label{lem:good}
If $x<y$ is a good descent pair, then $\cut j(w')+e_j\le\cut j(w)$ for all $j$.
\end{lemma}
\begin{proof}
Let $e_j>0$. We omit the index $j$. Let $F=\Phi(w)$ and $k=F-e$. We have $f'=f-2e\le2k$, $d'(x)=a=d(y)-e\le k$, and $d'(y)=g=d(x)-e\le k$.

\emph{Third classes.} We show that $d(r)\le k$ for every third class $r$. Suppose that $d(r)\ge k+1$. Let $o$ be the sum of $d(q)$ over the third classes $q\ne r$. Then
\[
2(d(r)+e)\ge2F+2\ge f+2=2e+a+g+d(r)+o+2,
\]
so $d(r)\ge a+g+o+2$. By (G3), $d(r)=2$ and $a=g=o=0$. Hence $f/2=e+1$, and since $F\le d(r)+e-1=e+1$, we have $F=e+1$. Let $\ell=\rho(x)$. Then $\rho(A)=\ell$ and $\rho(y)=\rho(D)=\ell+e$. Suppose that $r$ has the type of $\ell+e-1$. Then it has a path from the region $\ell+e-1$ up to the region $\ell+e+1$. It starts below $y$ and ends above $D$, a contradiction to (G1). So $r$ has the type of $\ell+e$. Suppose that $e$ is odd. Then $r$ has the type of $\ell-1$, and it has a path from the region $\ell-1$ up to the region $\ell+1$ and a path from the region $\ell+1$ down to the region $\ell-1$. This contradicts (G2). So $e$ is even, and $x$, $y$, and $r$ have the type of $\ell$. All other classes do not cross the cut, because $o=0$. So $w$ keeps the regions of the type of $\ell+1$, and $F$ is even. But $F=e+1$ is odd, a contradiction.

\emph{Parity.} By Lemma~\ref{lem:least} it remains to show that $k$ is even if $w'$ keeps a side of the cut and $f'=2k$. Then $f=2F$. Let $R$ be the type of the regions that $w'$ keeps.

If neither $x$ nor $y$ is of type $R$, then $w$ keeps the regions of type $R$, too, and $F$ is even. Moreover $e$ is even, because $x$ and $y$ have the same type. So $k$ is even.

Let $x$ be of type $R$. Since $w'(x)=A$, the integers $x$ and $A$ are in the same region, and $a=0$. Suppose that a third class $r$ crosses the cut. By Lemma~\ref{lem:keep}, its paths cross regions of type $R$ completely, and it has a path up and a path down over the region of $x$ and $A$. This contradicts (G2). So no third class crosses the cut, and $2F=f=d(x)+d(y)=2e+g$. Since $F\ge d(x)=e+g$, we get $g=0$ and $k=F-e=0$.

Let $y$ be of type $R$ and $x$ not. Since $w'(y)=D$, the integers $y$ and $D$ are in the same region, and $g=0$. Suppose that a third class crosses the cut. As before, it has a path up over the region of $y$ and $D$, which starts below $y$ and ends above $D$. This contradicts (G1). So $2F=f=2e+a$, and $F\ge d(y)=a+e$ gives $a=0$ and $k=0$.
\end{proof}

\section{Elements without a dominant class}
We say that the class of $i$ \emph{dominates} the cut $j$ if $d_j(i)>f_j/2$.

\begin{lemma}\label{lem:other}
Let $w(t)<t$, and suppose that the class of $t$ does not dominate the cut with the image $c=t-\frac12$. Then there is a $u$ in another class with $u<t\le w(u)$.
\end{lemma}
\begin{proof}
Otherwise only the class of $t$ crosses $c$ upwards. In the notation of Lemma~\ref{lem:flux}, $u(t)=f_j/2$. Since the path of $t$ crosses $c$ downwards, $d_j(t)=u(t)+v(t)>f_j/2$, a contradiction.
\end{proof}

In this section let $w\ne1$, and suppose that no class dominates a cut. Let $L=\max_i|w(i)-i|>0$. We choose $t$ with $t-w(t)=L$, and $u$ as in Lemma~\ref{lem:other}. If $w(t)>u$, then $w(u)-u>t-w(t)=L$, a contradiction. So $(u,t)$ is a descent pair, and $w(u)-w(t)\ge t-w(t)=L$. Hence there are descent pairs $(x,y)$ with $w(x)-w(y)\ge L$. For all descent pairs, $w(x)-w(y)\le2L$. We choose a descent pair $(x,y)$ for which $D-A=w(x)-w(y)$ is as large as possible. We show that it is good.

(G1) Let $s$ be in a third class, $s<y$, and $w(s)>D$. If $s\ge A$, then $(s,y)$ is a descent pair with $w(s)-w(y)>D-A$, a contradiction. If $s<A$, then $w(s)-s>D-A\ge L$, a contradiction.

(G1$'$) In the same way, if $s$ is in a third class and $s>x$, then $w(s)\ge A$. This implies (G2).

(G3) Let $e_j>0$, and let $c$ be an image of the cut $j$. Let $e^+$ be the number of translates $(x+kN,y+kN)$ of the interval $(x,y)$ that contain $c$, and let $e^-$ be the number of reflected intervals $(kN-y,kN-x)$ that contain $c$. Then $e_j=e^++e^-$. We define $a^\pm$ and $g^\pm$ in the same way for the intervals $(A,x)$ and $(y,D)$. Let $r$ be a third class, and let $u$ and $v$ be the numbers of its paths that cross $c$ upwards and downwards, so $d_j(r)=u+v$. We claim that
\begin{equation}\label{eq:uv}
\begin{aligned}
&\text{if }e^+>0,\text{ then }u\le g^++1\text{ and }v\le a^++1;\\
&\text{if }e^->0,\text{ then }u\le a^-+1\text{ and }v\le g^-+1 .
\end{aligned}
\end{equation}
Let $e^+>0$, and let $k$ be the smallest integer with $c\in(x+kN,y+kN)$. The paths of $r$ that cross $c$ upwards start below $c<y+kN$. By (G1) they end at most at $D+kN$. They are translates of one path by multiples of $N$, so their ends are above $c$ and congruent modulo~$N$. So $u$ is at most the number of integers $l\ge0$ with $D+(k-l)N>c$. For $l\ge1$ we have $c>x+(k-l)N$, and so $c>y+(k-l)N$ by the choice of $k$. Hence there are at most $g^+$ such $l\ge1$, and $u\le g^++1$. In the same way, with the largest such $k$ and with (G1$'$), we get $v\le a^++1$. The second line follows when we apply $z\mapsto-z$.

Let $d_j(r)\ge a_j+g_j+2=a^++a^-+g^++g^-+2$. If $e^+>0$ and $e^->0$, then \eqref{eq:uv} gives $2(u+v)\le a_j+g_j+4$, so $a_j=g_j=0$ and $u+v=2$. If $e^->0$ and $e^+=0$, we apply $z\mapsto-z$, so let $e^+>0$ and $e^-=0$. Then $u+v\le g^++a^++2$, so $a^-=g^-=0$ and $u+v=a^++g^++2$. No reflected image of $(A,D)$ contains $c$. An interval of length at least $N$ with integer ends contains a translate of every half-integer place, so $D-A<N$, and at most one translate of $(A,D)$ contains $c$. Since $e^+>0$, we get $a^+=g^+=0$, and $d_j(r)=2$.

By Lemma~\ref{lem:good}, this proves Proposition~\ref{prop:step} for elements without a dominant class.

\section{Elements with a dominant class}
Now suppose that some class dominates some cut. We fix such a class and an element $y$ of it with $w(y)<y$. Let $A=w(y)$. In the notation of Lemma~\ref{lem:flux}, the class of $y$ dominates the cut of $c$ if and only if $u(y)+v(y)>\sum_ru(r)$, that is,
\begin{equation}\label{eq:dom}
v(y)>\sum_{r\not\ni y}u(r).
\end{equation}
Here $v(y)$ is the number of translates of $(A,y)$ that contain $c$.

\subsection{The class dominates the cut below its place}\label{sec:imm}
Suppose that the class of $y$ dominates the cut with the image $y-\frac12$.

\begin{lemma}\label{lem:one}
Let $x<y$ be in different classes and not multiples of $M$, and let $A\le x$. If $e_j=1$ and the class of $y$ dominates the cut $j$, then $\cut j(w')+1\le\cut j(w)$.
\end{lemma}
\begin{proof}
We omit $j$. Let $k=d(y)-1$. Since $\Phi(w)\ge d(y)$, we have to show that $\Phi(w')\le k$. We have $f\le2d(y)-2=2k$, because $f$ is even. The value $A$ moves from $y$ to $x$, so $d'(x)=d(y)-1=k$. Moreover $d'(y)\le d(x)+1$, so $f'\le f\le2k$. For every class $r\not\ni y$ we have $d(r)\le f-d(y)\le d(y)-2$, so $d'(y)\le k$ and $d'(r)=d(r)\le k$ for the third classes. If $w'$ keeps a side of the cut, then $k=d'(x)$ is even by Lemma~\ref{lem:keep}.
\end{proof}

If $y-1$ is not a multiple of $M$, then we take $x=y-1$. It is not in the class of $y$, because $N$ is even. We have $A\le y-1$, and $e_j=1$ for the cut with the image $y-\frac12$ and $e_j=0$ for all other cuts. So Lemma~\ref{lem:one} proves Proposition~\ref{prop:step}.

Let $y-1$ be a multiple of $M$. Then we take $x=y-3$. Since $n\ge2$, it is not a multiple of $M$, and it is not in the class of $y$. The places $y-\frac12$ and $y-\frac32$ are images of the same cut $j$, and $j\in\{0,n\}$. The place $y-\frac52$ is an image of another cut $j'$. So $e_j=2$, $e_{j'}=1$, and $e_i=0$ for all other cuts~$i$.

This is the only point in the proof of Proposition~\ref{prop:step} where we use that $w$ is in $\SD$ and not only in $\SC$. For $m\in\Z$ and an integer $q$ with $0<q<N$ we have $\rho_0(mN+q)=2m+1$ and $\rho_n(M-mN-q)=-2m$. So for $i\in[n]$ we have $d_0(i)=2\bigl|\fl{w(i)/N}\bigr|$ and $d_n(i)=2\bigl|\fl{(M-w(i))/N}\bigr|$. So by Lemma~\ref{lem:par}, all $d_j(i)$ are even and $f_j$ is divisible by $4$ for $j\in\{0,n\}$. This also holds for $w'\in\SD$, so $b_j=0$ for $w$ and $w'$. Since $f_j<2d_j(y)$ and both sides are divisible by $4$,
\begin{equation}\label{eq:four}
f_j\le2d_j(y)-4 .
\end{equation}
We have $A\le y-3$. Indeed, $A\ne y-1$, because $y-1$ is fixed, and if $A=y-2$, then $d_j(y)=2$ and $f_j\le0$ by~\eqref{eq:four}, a contradiction.

\emph{The cut $j$.} Let $k=d_j(y)-2$. Then $d_j'(x)=k$ and $d_j'(y)\le d_j(x)+2$. So $f'_j\le f_j\le2k$ by~\eqref{eq:four}. For every class $r\not\ni y$ we have $d_j(r)\le f_j-d_j(y)\le d_j(y)-4$. So $d_j'(y)\le k$ and $d_j'(r)\le k$ for the third classes. Hence $\cut j(w')\le k\le\cut j(w)-2$.

\emph{The cut $j'$.} We show that the class of $y$ also dominates $j'$. Then Lemma~\ref{lem:one} applies. The integers between neighboring images of $j$ and $j'$ are exactly the elements of the class of $y$. So $\rho_{j'}(z)=\rho_j(z)$ if $z$ is not in the class of $y$, and otherwise these numbers differ by $1$. So $d_{j'}(y)\ge d_j(y)-2$. At most one class $r\not\ni y$ is mapped to the class of $y$. So $\sum_{r\not\ni y}d_{j'}(r)\le\sum_{r\not\ni y}d_j(r)+1=f_j-d_j(y)+1\le d_j(y)-3<d_{j'}(y)$ by~\eqref{eq:four}.

\subsection{The class does not dominate the cut below its place}
Suppose that the class of $y$ does not dominate the cut with the image $y-\frac12$. We choose a place $c_0$ such that the class of $y$ dominates the cut of $c_0$. By Lemma~\ref{lem:other} there is a $u$ in another class with $u<y\le w(u)$. If $u<A$, then the path of $u$ covers $(A,y)$, and it has a translate over every translate of $(A,y)$ that contains $c_0$. This contradicts~\eqref{eq:dom}. So $A\le u$. Among all $u\in[A,y)$ in other classes with $w(u)\ge y$ we choose $x$ such that $D=w(x)$ is as large as possible. Then $(x,y)$ is a descent pair. We show that it is good.

We use the notation $e^\pm,a^\pm,g^\pm$ from the previous section, and we write $e_0^+,a_0^+,g_0^+$ for the numbers at the place $c_0$. Then $v(y)=a_0^++e_0^+$, and the class of $x$ has $e_0^++g_0^+$ paths that cross $c_0$ upwards. Let $u_0(r)$ be the number of paths of a third class $r$ that cross $c_0$ upwards. By~\eqref{eq:dom},
\begin{equation}\label{eq:star}
a_0^+\ge1+g_0^++u_0(r).
\end{equation}

No path of a third class $r$ goes up and covers $(A,x)$, because then $u_0(r)\ge a_0^+$. This implies (G2). For (G1), let $s$ be in a third class, $s<y$, and $w(s)>D$. By the choice of $x$, $s<A$, and the path of $s$ covers $(A,x)$, a contradiction.

(G3) Let $e_j>0$, let $c$ be an image of the cut $j$, and let $u$ and $v$ be the numbers of paths of $r$ that cross $c$ upwards and downwards. Let $m=u_0(r)$. By~\eqref{eq:star} at least $m+1$ translates of $(A,x)$ contain $c_0$, so $x-A>mN$. The paths of $r$ are shorter than $(m+1)N$, because only $m$ of them cross $c_0$ upwards. So
\[
a^+\ge m,\qquad a^-\ge m,\qquad u\le m+1,\qquad v\le m+1 .
\]
Suppose that $d_j(r)\ge a_j+g_j+2$. Then $2m+2\ge u+v\ge2m+g_j+2$. So $u=v=m+1$ and $g_j=0$. The proof of~\eqref{eq:uv} shows that (G1) implies $u\le g^++1$ if $e^+>0$ and $v\le g^-+1$ if $e^->0$. Since $e_j>0$, one of these cases occurs, and $m+1\le1$. So $m=0$ and $d_j(r)=u+v=2$.

By Lemma~\ref{lem:good}, this completes the proof of Proposition~\ref{prop:step} and of Theorem~\ref{thm:main}.

\section{The conjecture of Lewis and Tenner}
\begin{proof}[Proof of Theorem~\ref{thm:conj}]
We have $\sum_jf_j=\dis(w)$ and $\cut j(w)\ge f_j/2$, so Theorem~\ref{thm:main} gives the lower bound. We have $m_j\le f_j$. If $b_j=1$, then $f_j/2$ is odd, so $f_j/2+b_j\le f_j$. Hence $\cut j(w)\le f_j$, and the upper bound follows. There is equality if and only if $\cut j(w)=f_j$ for all $j$.

Let $w$ have a window~\eqref{eq:sp}. Then only one class crosses cuts, and $m_j=f_j$ for all $j$. So $\cost(w)=\dis(w)$.

Conversely, let $\cut j(w)=f_j$ for all $j$, and let $w\ne1$. We first show that no cut is crossed by two classes. Otherwise $m_j<f_j$, so $f_j/2+b_j=f_j$. Then $f_j=2$, $b_j=1$, and both classes have $d_j=1$. But $w$ keeps a side of the cut, so all $d_j(i)$ are even by Lemma~\ref{lem:keep}, a contradiction.

Next we show that $w(i)$ is in the class of $i$ for all $i$. Suppose that this is not true for some $i$. We may assume that $w(i)>i$. Let $i_0=i$ and $i_{l+1}=w(i_l)$, and let $l\ge2$ be the smallest positive integer such that $i_l$ is in the class of $i$. Then $i_0,\dots,i_{l-1}$ are in different classes. Since $w$ is injective, $i_1$ is not fixed. The path of $i_0$ crosses the place $i_1-\frac12$, so the path of $i_1$ does not cross it, and it goes up. In the same way, $i_0<i_1<\dots<i_l$. If $i_l=-i+kN$, then $i_l-\frac12$ is an image of $i+\frac12$, and the paths of $i_{l-1}$ and of $i_0$ cross images of the same cut, a contradiction. So $i_l=i+kN$ with $k\ge1$. Let $p$ be the integer in $(i,i+N)$ of the form $-i+k'N$. It exists, because $i$ is not a multiple of $M$. Then $p-\frac12$ is an image of $i+\frac12$ and lies between $i$ and $i_l$. So it is crossed by the path of some $i_h$ with $h<l$, and it can only be the path of $i_0$. Since $i_1$ is not in the class of $i$, we have $i_1>p$. So the path of $i_0$ crosses $p+\frac12$, which is an image of $i-\frac12$. But the path of $i_{l-1}$ crosses $i_l-\frac12$, which is also an image of $i-\frac12$, a contradiction.

Now let $w(i)\ne i$ with $i\in[n]$. Suppose that $w(i)=-i+kN$. Then the path of $i$ is symmetric about the point $kM$. So the number of multiples of $M$ strictly inside this path is odd. The path crosses two images of the cut $0$ near every even multiple of $M$ and two images of the cut $n$ near every odd multiple of $M$. So $d_0(i)+d_n(i)$ is not divisible by $4$. But only the class of $i$ crosses these cuts, so $d_0(i)$ and $d_n(i)$ are $0$ or equal to $f_0$ and $f_n$, and these numbers are divisible by $4$ (see Section~\ref{sec:imm}), a contradiction. So $w(i)=i+kN$ with $k\ne0$. The path of $i$ crosses images of all cuts, so $w$ fixes all other classes. By Lemma~\ref{lem:par}, $k$ is even, and $w$ has a window~\eqref{eq:sp}.
\end{proof}

\section{Formalization and checks}
\begin{sloppypar}
Theorems~\ref{thm:main} and~\ref{thm:conj} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The files are in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{bac1447bc1889116aa4f30f61ea68345f422ad72}). The main statement is as follows, with some symbols written in ASCII. The structure \texttt{InC} and the relation \texttt{Cl} are as in~\cite{b}: \texttt{InC n w} means $w\in\SC$, and \texttt{Cl n x y} means that $x$ and $y$ are in the same class.
\end{sloppypar}
{\small
\begin{verbatim}
def InD (n : Nat) (w : Equiv.Perm Int) : Prop :=
  InC n w /\ Even {i : Int | 0 < i /\ w i < 0}.ncard /\
    Even {i : Int | i < n + 1 /\ (n + 1 : Int) < w i}.ncard

def IsTrD (n : Nat) (t : Equiv.Perm Int) : Prop :=
  InD n t /\ exists x y : Int, x != y /\ t x = y /\ t y = x /\
    forall i, Not (Cl n i x) -> Not (Cl n i y) -> t i = i

def cr (n j : Nat) (x y : Int) : Nat :=
  #{c in Ioc (min x y) (max x y) |
    (2 * n + 2 : Int) | c - (j + 1) \/ (2 * n + 2 : Int) | c + j}

def crs (n : Nat) (w : Equiv.Perm Int) (j : Nat) : Nat :=
  sum i in Icc (1 : Int) n, cr n j i (w i)

def Keeps (n : Nat) (w : Equiv.Perm Int) (j : Nat) : Prop :=
  (forall i : Int, |i| <= j -> |w i| <= j) \/
  forall i : Int, |i - (n + 1)| <= n - j -> |w i - (n + 1)| <= n - j

noncomputable def costD (n : Nat) (w : Equiv.Perm Int) : Nat :=
  sum j in range (n + 1),
    max (crs n w j / 2 +
        if Keeps n w j /\ Odd (crs n w j / 2) then 1 else 0)
      ((Icc (1 : Int) n).sup fun i => cr n j i (w i))

theorem Bargain.affine_D_formula (hn : 2 <= n) (hw : InD n w) :
    IsLeast {c : Rat | exists l : List (Equiv.Perm Int),
      (forall t in l, IsTrD n t) /\ l.prod = w /\ cost n l = c}
      (costD n w)
\end{verbatim}
}
\begin{sloppypar}
In \texttt{cr}, the integer $c$ stands for the place $c-\frac12$. The number \texttt{cost n l} is the sum of $\dis(t)/2$ over the list \texttt{l}. The statement includes that the minimum exists, and in particular that the transpositions generate the group. The second condition in \texttt{InD} counts the $i<M$ with $w(i)>M$. By $w(N-i)=N-w(i)$ this is the same number as in the introduction (\texttt{ncard\_mid}).

The formal proof follows Sections 2--6. Lemma~\ref{lem:par} is \texttt{ncard\_S} and \texttt{ncard\_Z}, the description of the transpositions is \texttt{Tr.inD} and \texttt{not\_cl}, the function $\rho_j$ is \texttt{rg} (for the cut $j$ with the first argument $j+1$), and~\eqref{eq:sum} is \texttt{sum\_rg}. Lemma~\ref{lem:flux} is contained in \texttt{sum\_ta} and \texttt{uc\_sum}, and Lemma~\ref{lem:keep} is \texttt{Pre.par}. Lemma~\ref{lem:low} is \texttt{low\_cut}, Proposition~\ref{prop:step} is \texttt{exists\_step}, Lemma~\ref{lem:good} is \texttt{cutK}, and Lemma~\ref{lem:other} is \texttt{other}. The two choices of a good pair are \texttt{pairN} and \texttt{pairS}. Lemma~\ref{lem:one} is \texttt{cutE}, and the other steps of Section~\ref{sec:imm} are \texttt{center4}, \texttt{cutC}, and \texttt{shift2}. Theorem~\ref{thm:conj} is \texttt{Bargain.affine\_D\_cost}. Its formal proof does not use the formula. It is the proof in the second version of this note.
\end{sloppypar}

{\raggedright The proof of Theorem~\ref{thm:main} is in the files \path{Proofs/AdBase.lean}, \path{Proofs/AdCut.lean}, \path{Proofs/AdStep.lean}, \path{Proofs/AdPair.lean}, \path{Proofs/AdMain.lean}, and \path{Proofs/AdFormula.lean}. The proof of Theorem~\ref{thm:conj} is in the files \path{Proofs/BdBase.lean}, \path{Proofs/BdMove.lean}, \path{Proofs/BdTerm.lean}, and \path{Proofs/BdMain.lean}. They use some general lemmas from the files of~\cite{b}. The files \path{Proofs/Check/BargainF.lean} and \path{Proofs/Check/BargainD.lean} print the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

We found the formula by computer. We computed the costs of all elements of cost at most $40$, $30$, $20$, $15$, $11$, $10$ for $n=2,3,4,5,6,7$ with Dijkstra's algorithm, and the formula was correct in all cases. We searched for earlier answers to the question on 26 December 2026 (arXiv, OpenAlex, Zenodo, and GitHub) and found none.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Versions~1 and~3 were reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}